\documentclass[10pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,hmargin=2.4cm,vmargin=2.2cm]{geometry}
\usepackage{amssymb,booktabs,graphicx}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{proposition}[theorem]{Proposition}\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{remark}[theorem]{Remark}\newtheorem{question}[theorem]{Question}
\newcommand{\Z}{\mathbb Z}\newcommand{\KG}{K_G}\newcommand{\XDG}{X_{DG}}\newcommand{\AK}{\mathrm{AK}}
\title[On a Dunfield--Gong 4-sphere]{\texorpdfstring{A Dunfield--Gong 4-sphere and the Akbulut--Kirby presentation $\AK(3)$}{A Dunfield-Gong 4-sphere and the Akbulut-Kirby presentation AK(3)}}
\author{Maksym Yaromych}
\address{Yaromych Discovery Lab}
\urladdr{https://orcid.org/0009-0005-3299-6695}
\date{30 December 2026}
\begin{document}
\begin{abstract}
Dunfield and Gong showed that the knot $\KG=18nh_{00000601}$ is slice in a homotopy 4-ball. Let $\XDG$ be the homotopy 4-sphere obtained by capping it off. A recent preprint of Oliveira-Smith argues that $\XDG$ is standard, so that $\KG$ is slice in $B^4$. We show that one step of that argument, the cancellation of a $(1,2)$-handle pair, fails for the Kirby diagram given there: the 2-handle in question cannot cancel any 1-handle, because it and the two 1-handles form a 4-manifold whose fundamental group is not abelian. We also show that the presentation of the trivial group read from the diagram is Andrews--Curtis equivalent to $\AK(3)$, so a trivialisation of the diagram by handle slides and cancellations alone would settle a well-known open case. We do not decide whether $\XDG$ is standard. We reduce this question to one gluing map of the 0-surgery on $13n469$.
\end{abstract}
\maketitle
\section{Introduction}
The smooth 4-dimensional Poincar\'e conjecture says that every homotopy 4-sphere is diffeomorphic to $S^4$. One way to look for counterexamples is to find a knot that is slice in a homotopy 4-ball but not in $B^4$. In a large experiment on slice knots Dunfield and Gong \cite{DG} found that the knot $\KG=18nh_{00000601}$ bounds a smooth disk in a homotopy 4-ball. Whether $\KG$ is slice in $B^4$ was left open there. Capping off the homotopy ball we get a homotopy 4-sphere $\XDG$. Oliveira-Smith \cite{OS} drew a handle diagram of $\XDG$ with two 1-handles \cite[Lemma 2.1]{OS} and gave an argument that $\XDG$ is diffeomorphic to $S^4$.

This note has two purposes. We explain why the argument is incomplete (Theorem~\ref{main}), and we show why a repair by the same moves would be remarkable: it would prove that the presentation $\AK(3)$ of Akbulut and Kirby satisfies the Andrews--Curtis conjecture (Theorem~\ref{ak}), which is the shortest open case. The statement that $\XDG$ is standard may well be true, and nothing here speaks against it. In Section~\ref{sec:red} we reduce it to a question about one diffeomorphism of a closed 3-manifold.

\section{Setting}
We use the notation of \cite{OS}. The Kirby diagram of $\XDG$ there has two dotted circles $x$ (black) and $y$ (blue), a 0-framed 2-handle $J$ (purple), a 1-framed 2-handle $R$ (red) and a 4-handle. The knot $\KG$ is the belt circle of $R$. We refer to version 1 of \cite{OS}, which was the only version on 30 December 2026. The proof of \cite[Theorem 1.1]{OS} slides $R$ under $y$, states that $R$ and $x$ then form a cancelling pair, cancels them, and finishes with Gabai's Property R theorem.

We extracted planar diagram codes of the figures of \cite{OS} from their vector graphics, before and after the slide. The following checks show that the codes are the intended ones. Surgery on all four curves gives $S^3$; the dual knot of $R$ is $\KG$, with the framing 1 slope as its meridian; $\KG$ is the census knot $18nh_{00000601}$; without $R$ the boundary is $S^3_0(K_B)$. The statements below hold for both diagrams.

\section{The red handle does not cancel}
Let $X_R$ be the union of the 0-handle, the two 1-handles and $R$, and define $X_J$ in the same way.
\begin{theorem}\label{main}
\begin{enumerate}
\item With suitable generators, $\pi_1(X_R)=\langle x,y\mid xy^2x^{-1}y^{-1}x^{-1}y^{-1}\rangle$. This group is not abelian.
\item $\partial X_R=S^3_0(13n469)$ and $\partial X_J=S^3_0(K_B)$. Neither is $S^1\times S^2$.
\end{enumerate}
Hence neither $R$ nor $J$ can cancel a 1-handle after isotopies, slides over and under 1-handles, and slides of 1-handles.
\end{theorem}
\begin{proof}
The moves listed do not change the diffeomorphism type of $X_R$ or $X_J$. If the 2-handle cancelled a 1-handle, the manifold would be $S^1\times B^3$, with group $\Z$ and boundary $S^1\times S^2$.

(1) Figure~\ref{fig} shows $x$, $y$ and $R$ after the slide; $J$ is omitted. The circle $x$ passes over $y$ at both of their crossings. So we may place $x$ in the plane $z=1$ and $y$ in the plane $z=0$, where they bound disjoint flat disks $D_x$ and $D_y$. Follow $R$ downwards from its upper left corner. At each crossing its height is above or below that of the circle it crosses, and it changes sides only inside the disks. It meets, in this order, $D_y$ and $D_x$ upwards, $D_y$ downwards twice, $D_x$ downwards, $D_y$ upwards and $D_x$ upwards. This gives the word $yxy^{-2}x^{-1}yx$, which is a cyclic rotation of the inverse of the relator above. SnapPy \cite{SnapPy} gives the same word from the link group. The permutations $x=(0\,1)(2\,3)$ and $y=(1\,2\,3)$ of $\{0,1,2,3\}$, composed as functions, satisfy the relation and do not commute (checked in Lean, \texttt{red\_not\_abelian}).

(2) The exterior of the dual knot of $J$ in $S^3$ is isometric to the exterior of $13n469$, and the isometry takes the framing 0 slope to the meridian. So $X_R$ is bounded by the 0-surgery on $13n469$. The dual of $R$ is $\KG$, whose 0-surgery is $S^3_0(K_B)$. Both knots are non-trivial, and by Gabai \cite{Gabai} only the unknot has 0-surgery $S^1\times S^2$.
\end{proof}
\begin{figure}[ht]\centering
\includegraphics{fig_link}
\caption{The dotted circles $x$ (black) and $y$ (blue) and the attaching circle $R$ (red) after the slide, simplified to 12 crossings. The curve $J$ is omitted. An isometry of link exteriors that preserves colours and meridians identifies this link with the corresponding curves in \cite{OS}.}\label{fig}
\end{figure}
\begin{remark}
What holds after the slide is a pairwise statement. The link $R\cup x$ is a Hopf link, and $R\cup y$ and $x\cup y$ are unlinks. But $R\cup x\cup y$ is a hyperbolic link of volume $13.5736\ldots$. Cancellation needs the triple: $R$ must meet once a disk that is bounded by $x$ \emph{and is disjoint from $y$}.
\end{remark}
\begin{remark}
Francisco, Greamo and Tong \cite{FGT} filled $x$ and $R$ in SnapPy and found that the remaining dotted circle becomes knotted. Theorem~\ref{main} explains this. In our diagrams the image of $y$ is $13n469$, whereas after a genuine cancellation it would be an unknot.
\end{remark}

\section{\texorpdfstring{The presentation is $\AK(3)$}{The presentation is AK(3)}}
\begin{theorem}\label{ak}
Let $P=\langle x,y\mid xy^2x^{-1}y^{-1}x^{-1}y^{-1},\ y^{-1}x^{-1}y^{-1}xy^{-1}x^{-1}yxy^3xy^{-2}\rangle$ be the presentation given by $(R,J)$. Then $P$ is Andrews--Curtis trivial if and only if $\AK(3)=\langle x,y\mid xyx=yxy,\ x^3=y^4\rangle$ is.
\end{theorem}
\begin{proof}
A list of $166$ elementary moves carries $P$, and a list of $77$ moves carries $\AK(3)$, to one pair of words. The moves are Andrews--Curtis moves and Nielsen automorphisms applied to both relators. The lists were checked by a Python program and in the kernel of Lean 4 (ancillary file \texttt{Fox.lean}, theorems \texttt{dg\_to\_meet} and \texttt{ak3\_to\_meet}). The Lean file also checks that every Nielsen move in the lists replaces a generator by its product with another letter. Automorphisms do not affect triviality: if $(r,s)$ can be moved to $(x,y)$, then $(\varphi r,\varphi s)$ can be moved to $(\varphi x,\varphi y)$, a basis, and Nielsen moves carry it to $(x,y)$.
\end{proof}
Miasnikov and Myasnikov \cite{Mia} and Havas and Ramsay \cite{HR} showed that a balanced presentation of the trivial group on two generators is Andrews--Curtis trivial if its total length is at most 12, and trivial or equivalent to $\AK(3)$ if the length is 13; see also \cite{Length14}. For $\AK(3)$ itself the question is open. It is also open whether $\AK(3)$ is \emph{stably} trivial, that is, trivial if one may add and remove generators $z$ together with relators $z$: a proof in the first version of \cite{RL} was withdrawn in the second version because of a misprint in an older source \cite[Appendix F]{RL}.
\begin{corollary}
Suppose the diagram of $\XDG$ can be reduced to the empty one by handle slides, isotopies and cancellations of $(1,2)$-pairs, without new handles. Then $\AK(3)$ is Andrews--Curtis trivial. If the creation of $(1,2)$-pairs is allowed too, then $\AK(3)$ is stably trivial.
\end{corollary}
\begin{corollary}
The link $\KG\cup 13n469$ of the two belt circles is a 2-component R-link of fibred knots. If it satisfies the Generalized Property R Conjecture, then $\AK(3)$ is Andrews--Curtis trivial.
\end{corollary}
\begin{proof}
Meridians of the link components give $P$ in $\pi_1(\#^2S^1\times S^2)$, and handle slides change it by Andrews--Curtis moves \cite[Section 7]{GST}. Knot Floer homology shows that the knots are fibred, of genus 5 and 2.
\end{proof}

\section{\texorpdfstring{Consequences for $\KG$}{Consequences for the knot}}
\begin{proposition}
If the diagram of $\XDG$ reduces to the empty one by handle slides, isotopies, and creation or cancellation of $(1,2)$-pairs, then $\KG$ is ribbon.
\end{proposition}
This is Lemma 5.1 of Abe and Tange \cite{AT}, applied to the diagram without the 4-handle, which is a diagram of a homotopy 4-ball; recall that $\KG$ is the belt circle of $R$. The proof in \cite{OS} uses only such moves. So if it were complete, it would show that $\KG$ is ribbon, not that $\KG$ is a candidate for a counterexample to the Slice--Ribbon Conjecture. As it stands it shows neither property. What remains is that $\KG$ is slice, and handle-ribbon, in the homotopy 4-ball obtained from $\XDG$ \cite{DG,OS}.

\section{A reduction}\label{sec:red}
\begin{theorem}
$X_R$ is diffeomorphic to the exterior of a ribbon disk $D_0\subset B^4$ of $13n469$ with two minima and one saddle. Hence $\XDG=(B^4\setminus\nu D_0)\cup_f\bigl(-X_0(13n469)\bigr)$ for some diffeomorphism $f$ of $S^3_0(13n469)$.
\end{theorem}
\begin{proof}
A band given in the data files turns $13n469$ into the 2-component unlink. The band is untwisted in the diagram. Let $U$ be the curve which bounds a thin disk around the core of the band; the knot pierces this disk once at each end. Then 0-surgery on $13n469\cup U$ gives $\#^2S^1\times S^2$. (As a check we added up to six full twists to the disk; none of the resulting loops with linking number 0 has this property.) The complement of $U$ in $S^3_0(13n469)$ and the complement of $R$ in $\#^2S^1\times S^2$ are isometric (volume $7.3277\ldots$), and the isometry matches the slopes with fillings $\#^2S^1\times S^2$ and $S^3_0(13n469)$. By Laudenbach and Po\'enaru \cite{LP} the resulting diffeomorphism of $\#^2S^1\times S^2$ extends over $\natural^2S^1\times B^3$, so the two handlebodies agree. The rest of $\XDG$ is $J$ and the 4-handle, which is the trace of the dual knot $13n469$ turned upside down.
\end{proof}
If $f$ extends over either side, then $\XDG$ is $S^4$. According to Regina \cite{Regina}, $S^3_0(13n469)$ contains a torus $T$ that separates a manifold with the group of the Klein bottle from the exterior of the figure-eight knot. So twists along $T$ are the essential part of $f$. For the Akbulut--Kirby spheres such twists were absorbed by a fishtail neighbourhood \cite{Gompf}. We looked for a suitable curve on $T$ in a limited search and found none.
Another approach is to triangulate $\XDG$ and to simplify the triangulation, as Faber, Murphy and Tange \cite{FMT} recently did for the Miyazawa homotopy sphere. We have not tried this.
\begin{question} Is $\XDG$ diffeomorphic to $S^4$? Is $18nh_{00000601}$ smoothly slice in $B^4$? \end{question}

\section{What was checked, and how}
\begin{tabular}{@{}p{.44\textwidth}p{.50\textwidth}@{}}\toprule
Statement & Evidence\\ \midrule
Word of $R$ has a non-abelian image in $S_4$ & Lean 4, Python\\
Moves from $P$ and $\AK(3)$ to one pair & Lean 4, Python\\
Word of $R$ & read off from Figure \ref{fig} (no human check), and two programs\\
Word of $J$ & two programs, one based on SnapPy\\
Knot and slope identifications & SnapPy isometries of triangulations\\
$S^3$ recognition, torus in $S^3_0(13n469)$ & Regina\\
Diagram agrees with \cite{OS} & checks in Section 2; no human check\\
Handle calculus, Theorems of Gabai and Laudenbach--Po\'enaru & cited, not formalised\\ \bottomrule
\end{tabular}

\medskip
\subsection*{Scope} The note concerns the diagram and the argument in version~1 of \cite{OS} only. It is possible that the diagram there contains a misprint, or that the argument can be repaired.

\subsection*{Use of AI} The statements, the proofs, the programs, the Lean file, the figure and the text were produced with Claude (Anthropic, model Opus~5.6). The author chose the problem, directed the work and takes responsibility for the note; the author declares an understanding of some parts of it, not of all. A separate instance of the same model acted as a hostile referee. It extracted the diagrams from \cite{OS} again with its own program and confirmed Theorem~\ref{main}, and it replayed the moves of Theorem~\ref{ak} with its own code. It pointed out false statements about the literature in an earlier version, which have been corrected. It shares the blind spots of the author model. No human expert has checked the note so far.

\end{document}